\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=24mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}

\newcommand{\STF}{\operatorname{Sym}_0}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dd}{\mathrm{d}}
\title{A Uniform Direction Symmetrizer for a Uniaxial\texorpdfstring{\\}{ }Shear-Relaxation Shock Family}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{December 28, 2026 \quad (T183-A, Rev1)}
\begin{document}
\maketitle
\begin{abstract}
Real subluminal characteristic speeds do not by themselves imply a complete, uniformly conditioned characteristic basis. For a shear-only Israel--Stewart-type model with equation of state $p=\varepsilon/3$, relaxation ratio $b_\pi=21/10$, expansion coupling $\delta_{\pi\pi}/\tau_\pi=2/3$ and $\tau_{\pi\pi}=0$, we construct an explicit smooth positive direction symmetrizer for the constrained nine-field frozen local-rest-frame evolution symbol. The construction covers the entire closed uniaxial shock-state range $0\le R\le(881-\sqrt{103761})/1681$, including equilibrium, propagation axes, the triple zero root and any positive-mode coincidences. In fact it holds on $0\le R\le1/3$. A positive diagonal weight symmetrizes the three-dimensional squared velocity block; its inverse yields a basis-free lift that controls the zero-speed subspace as well. All nonzero squared speeds lie strictly between $1/7$ and $319/320$, proven analytically and independently certified by exact rational Bernstein bounds for shifted determinants. The result verifies uniform strong hyperbolicity in the normalized frozen local-rest-frame sense for this particular continuation, without a strictly positive cubic discriminant assumption. It does not assert nonlinear Cauchy well-posedness on an open state set, arbitrary-foliation hyperbolicity, or shock stability.
\end{abstract}

\section{Question and relation to prior work}
Transient relativistic shear relaxation can regularize stationary shocks only within a restricted characteristic-speed window. A second, distinct question is whether the full spatial principal symbol at states of such a shock has a well-conditioned characteristic basis, including propagation transverse or oblique to the shock. A real characteristic polynomial with subluminal roots is insufficient: a nontrivial Jordan block may have exactly such roots. We address this second question for a specific tuned continuation rather than optimizing transport coefficients or analyzing nonlinear time evolution.

General nonlinear causality constraints for dissipative fluids are developed in Ref.~\cite{bemfica2021}. The closest general strong-hyperbolicity framework is Cordeiro et al.~\cite{cordeiro2026}, which treats a broader class of bulk and shear theories, includes baryon conservation (without diffusion), and addresses fixed as well as dynamical metrics. Their v1 Theorem 2, condition (43a), uses a strictly positive discriminant for its characteristic cubic as part of a sufficient criterion. In the nine-field specialization studied here the squared-speed cubic necessarily has repeated positive roots at equilibrium and along the uniaxial direction. A strict cubic-discriminant sufficient condition, read literally for these coincident roots, cannot certify the full closed family. This observation is not a counterexample to that theorem: a sufficient condition need not be necessary, and simply suppressing bulk or baryon modes in a larger formulation does not automatically identify the resulting theorem with a constrained reduced symbol. We give a direct construction in the actual reduced equations, not a new general hyperbolicity theorem. The comparison is specifically to the v1 criterion and makes no priority or exclusion claim about later versions or other prior results.

Bemfica~\cite{bemficaShock} establishes finite-time gradient blow-up for suitable data in separately treated plane-symmetric regimes, including shear. That is a dynamical $1+1$-dimensional symmetry reduction, whereas our perturbations at a uniaxial state have all three velocity and all five shear components and arbitrary spatial covectors. His shear equation uses the coefficient $4\delta_{\pi\pi}/3$ for expansion (Eq.~(20) in v2); numerical values of $\delta_{\pi\pi}$ cannot be compared without translating this normalization. Our result neither proves nor excludes such blow-up. It checks an additional necessary principal-part property of a particular smooth-profile family.

\section{Frozen equations and principal time matrix}
Use signature $(-,+,+,+)$, units with light speed one, positive energy $\varepsilon$, enthalpy $w=\varepsilon+p$, and $p=\varepsilon/3$. The variables obey
\begin{align}
T^{\mu\nu}&=wu^\mu u^\nu+pg^{\mu\nu}+\pi^{\mu\nu},&
\nabla_\mu T^{\mu\nu}&=0,\\
u_\mu u^\mu&=-1,&
\pi^{\mu\nu}=\pi^{\nu\mu},\quad
u_\mu\pi^{\mu\nu}&=0,\quad g_{\mu\nu}\pi^{\mu\nu}=0.
\end{align}
Here $\Delta^{\mu\nu}=g^{\mu\nu}+u^\mu u^\nu$ and
\[
\Delta^{\mu\nu}_{\alpha\beta}
=\tfrac12(\Delta^\mu_\alpha\Delta^\nu_\beta+
\Delta^\mu_\beta\Delta^\nu_\alpha)
-\tfrac13\Delta^{\mu\nu}\Delta_{\alpha\beta},
\qquad
\sigma^{\mu\nu}=\Delta^{\mu\nu}_{\alpha\beta}\nabla^\alpha u^\beta.
\]
The shear equation, divided by its positive relaxation time, has principal terms
\begin{equation}\label{eq:cov}
\Delta^{\mu\nu}_{\alpha\beta} u^\rho\nabla_\rho\pi^{\alpha\beta}
+2\frac{\eta}{\tau_\pi}\sigma^{\mu\nu}
+d\,\pi^{\mu\nu}\nabla_\rho u^\rho
=\text{algebraic sources},
\quad
d=\frac23,\quad \frac{\eta}{\tau_\pi}=\frac{w}{b},\quad b=\frac{21}{10}.
\end{equation}
The actual operating point is $\tau_{\pi\pi}=0$; the algebraic terms include relaxation and a derivative-free quadratic shear source with nonnegative normalized coupling. No other derivative couplings, vorticity, bulk, or diffusion variables are included. The trace-free stress and conformal equation of state do not imply full Weyl covariance of the tuned constitutive equation.

At a frozen point in an orthonormal local rest frame (LRF), let
\[
u=(1,0,0,0),\quad P=\pi_{\mathrm{sp}}/w=\diag(R,-R/2,-R/2),
\quad a=b^{-1}=10/21,\quad M=I+P.
\]
Index $L$ denotes the first (longitudinal) axis and $T$ either of the two transverse axes. Varying the covariant constraints gives
\begin{equation}\label{eq:tangent}
\delta u^0=0,\quad \delta\pi^{00}=0,\quad
\delta\pi^{0i}=\pi^{ij}\delta u_j,\quad \sum_i\delta\pi^{ii}=0.
\end{equation}
For example, varying $u_\mu\pi^{\mu i}=0$ gives the third identity, so mixed temporal-spatial shear cannot be discarded in the momentum perturbation. Equivalently the mixed components are generated by an infinitesimal boost of the rest shear. These constraints are exhaustive: three spatial velocities, one energy, and five spatial symmetric trace-free shear components are free.

Write the independent perturbations $v=\delta u_{\mathrm{sp}}$, $e=\delta\varepsilon/w$, $t=\delta\pi_{\mathrm{sp}}/w\in\STF(3)$, where $w$ is the \emph{frozen} scalar, not a variable being differentiated. The stress variations are
\[
\delta T^{00}/w=e,\quad \delta T^{0i}/w=(Mv)_i,\quad
\delta T^{ij}/w=e\delta_{ij}/3+t_{ij}.
\]
At the frozen point the principal material derivative in \eqref{eq:cov} is the spatial STF part of $\partial_0\delta\pi$, and the projected shear gradient and expansion contain spatial velocity derivatives only. Coefficient and background derivatives contribute lower-order terms. Hence
\begin{align}
M\partial_0 v&=-\nabla e/3-\operatorname{div}t,\\
\partial_0 e&=-\operatorname{div}(Mv),\\
\partial_0 t&=-a(\nabla v+(\nabla v)^T-\tfrac23 I\operatorname{div}v)\notag\\
&\quad-\tfrac23 P\operatorname{div}v .
\end{align}
Use $(\nabla v)_{ij}=\partial_i v_j$ and $(\operatorname{div}t)_i=\partial_j t_{ij}$. Put $z=(e,t)\in Z=\mathbb R\oplus\STF(3)$ with metric $\|z\|_G^2=e^2+\tr(t^Tt)$. For unit spatial covector $n$ identified with a vector in the LRF,
\begin{align}
B_0z&=ne/3+tn,\\
Cv&=\big(n^TMv,\ a(nv^T+vn^T-\tfrac23 I(n\cdot v))
+\tfrac23 P(n\cdot v)\big),\\
A^0&=\diag(M,I_6),\\
A(n)&=\begin{pmatrix}0&B_0\\ C&0\end{pmatrix}.
\end{align}
When $M$ is invertible, the evolution symbol for the plane wave pencil $A(n)-cA^0$ is
\begin{equation}\label{eq:block}
L=(A^0)^{-1}A(n)=\begin{pmatrix}0&B\\ C&0\end{pmatrix},
\qquad B=M^{-1}B_0.
\end{equation}
This $3+6$ decomposition follows from the nine independent equations and the time matrix, not only from a characteristic determinant. In particular, perturbations need not preserve the uniaxial form of the background.

\section{Exact closed shock-state range}
The longitudinal shear pressure in the shock rest frame is denoted $\pi_L$ (its LRF value), with $R=\pi_L/w$. For the prescribed stationary planar shock family take upstream velocity $-V$, downstream velocity $-1/(3V)$, and $1/3<V^2<61/63$. To see the cap, the longitudinal nonequilibrium speed squared along the axis is
\begin{equation}\label{eq:long}
c_{\rm NL}^2=\frac13+\frac{4a/3+dR}{1+R},
\qquad c_L^2=c_{\rm NL}^2(0)=\frac{61}{63}.
\end{equation}
The axis value also follows by specializing the squared symbol below. With upstream energy normalized to one, conservation of the fluxes yields
\[
C_1=-\frac{4V}{3(1-V^2)},\quad
C_2=\frac{3V^2+1}{3(1-V^2)},\quad
\varepsilon=\frac{C_1}{v_s}-C_2,\quad
\pi_L=C_2-C_1v_s-\varepsilon/3
\]
where $v_s$ here denotes the local shock-frame fluid velocity, not the upstream speed. These follow from $C_1=(w+\pi_L)\gamma^2v_s$ and $C_2=C_1v_s+p+\pi_L$. The equilibrium flux equations give the two stated endpoint velocities. Writing $\theta=V^2$, $y=-v_s/V$ gives
\begin{equation}\label{eq:range}
R(\theta,y)=\frac{(1-y)(3\theta y-1)}{4-y(3\theta+1)},\qquad
\frac1{3\theta}\le y\le1,\quad \frac13<\theta<\frac{61}{63}.
\end{equation}
The denominator is at least $3(1-\theta)>0$ and $R\ge0$. The $y$ interval expands with $\theta$, and
\[
\partial_\theta R=\frac{3y(1-y)(3-y)}{[4-y(3\theta+1)]^2}\ge0.
\]
At the limiting value $\theta_*=61/63$, multiplying $R-r$ by its denominator gives
\[
f_r(y)=-3\theta_* y^2+(3\theta_*+1)(1+r)y-1-4r .
\]
Its discriminant vanishes at the smaller algebraic root
\begin{equation}\label{eq:Rstar}
R_*=\frac{881-\sqrt{103761}}{1681}=0.3324690404\ldots.
\end{equation}
Indeed $322<\sqrt{103761}<323$ implies $0<R_*<1/3$ and the vertex
$y_*=(3\theta_*+1)(1+R_*)/(6\theta_*)$ lies in $(1/(3\theta_*),1)$; both inequalities follow already from $0<R_*<1/3$. Thus $f_{R_*}=-3\theta_*(y-y_*)^2\le0$ and equality holds at the interior vertex.

For the prescribed continuous connecting profiles the entire interval in $y$ is traversed. For clarity, the stationary quadrature of the continuation (with positive relaxation time normalized as $\tau_\pi/\tau_{\pi,f}=(\varepsilon/\varepsilon_f)^{-1/4}$ and normalized algebraic coupling $\ell\ge0$) is
\[
\frac{\dd\xi}{\dd v_s}=
\left(\frac{\varepsilon}{\varepsilon_f}\right)^{-1/4}
\frac{(1+R)(v_s^2-c_{\rm NL}^2)\gamma^3}{R(1+\ell R)} .
\]
Only its range is needed: $d>4a/3$ implies $c_{\rm NL}^2\ge c_L^2>V^2$, so the quadrature is strictly negative, with simple endpoint poles for every strict shock in the window. The endpoints give $R=0$ and the profile crosses every intermediate $y$. As $\theta\uparrow\theta_*$, $R(\theta,y_*)\to R_*$. By continuity the closure of the union of these state ranges is exactly $[0,R_*]$. This does not require a smooth connecting profile at the limiting speed. In what follows we use the larger rational interval $[0,1/3]$; therein $\tfrac56 I\le M\le\tfrac43 I$.

\section{Uniform strong hyperbolicity}
\begin{theorem}\label{thm:main}
For the normalized nine-field LRF evolution symbol \eqref{eq:block} with the coefficients of \eqref{eq:cov}, for every $R\in[0,1/3]$ and $n\in S^2$, there is an explicit symmetric positive form $H(R,n)$, smooth on this closed domain (with local smooth extension), satisfying
\[
HL=L^T H,\qquad m I\le H\le M_H I
\]
in fixed orthonormal perturbation coordinates, with constants $0<m\le M_H<\infty$ independent of $R,n$. The characteristic speeds are three semisimple zeros and six nonzero real speeds $\pm\sqrt{\mu_j}$, where
\begin{equation}\label{eq:margins}
\frac17<\mu_j<\frac{319}{320},\qquad j=1,2,3 .
\end{equation}
The assertions include every multiplicity, including equilibrium and axial directions. In particular they apply throughout the closed shock-state range \eqref{eq:Rstar}.
\end{theorem}
\subsection{Positive diagonal symmetrization of the squared block}
Let $Q=BC$. Applying the shear part of $C$ to $n$ directly gives
\begin{equation}\label{eq:Q}
MQ=aI+\frac a3nn^T+\frac23 Pnn^T+\frac13 nn^TM.
\end{equation}
With $p_i=P_{ii}$, $h_i=1+p_i$, this reads
$h_iQ_{ij}=a\delta_{ij}+K_{ij}n_i n_j$,
$K_{ij}=(a+1+2p_i+p_j)/3$. Let $k=(1+a)/3=31/63$, $h=1+R$, $g=1-R/2$. Then
\[
K_{LL}=k+R,\qquad K_{LT}=k+R/2,\qquad
K_{TL}=k,\qquad K_{TT}=k-R/2 .
\]
All are positive on the domain. Define
\begin{equation}\label{eq:D}
D=\diag(hK_{TL},gK_{LT},gK_{LT}).
\end{equation}
The off-diagonal $LT$ entries of $DQ$ are equal because their factors are $K_{TL}K_{LT}$ in either order; the transverse weights coincide. Thus $DQ=Q^TD$, and $D\ge(5/6)kI>0$. The conjugate $S=D^{1/2}QD^{-1/2}$ is symmetric. In invariant notation $D$ uses only the axial projector and its complement; at equilibrium it is $kI$.

\subsection{Analytic squared-speed margins}
For the proof of the spectrum only, rotate the transverse plane to write $n=(x,y,0)$ with $s=x^2$, $y^2=1-s$. There is one unused transverse polarization with eigenvalue $a/g$. The plane block of $S$ has diagonal entries
\[
\frac{a+K_{LL}s}{h},\qquad \frac{a+K_{TT}(1-s)}{g},
\]
and squared off-diagonal entry $K_{LT}K_{TL}s(1-s)/(hg)$. Since
$K_{LL}K_{TT}-K_{LT}K_{TL}=-R^2/2$, its determinant times $hg$ is
\[
N_0=a^2+a[K_{LL}s+K_{TT}(1-s)]-\frac{R^2}{2}s(1-s).
\]
The diagonal entries are positive and $N_0\ge a^2-1/72>0$. For $I-S$ the plane diagonal gaps have numerators at least $1-a-k=2/63$; the plane determinant times $hg$ equals
\begin{align*}
N_1={}&(h-a)(g-a)-(g-a)K_{LL}s\\
&\quad -(h-a)K_{TT}(1-s)-\frac{R^2}{2}s(1-s).
\end{align*}
A direct expansion supplies the completed square
\begin{align}
6b^2N_1&=3[Rb(s-1/2)-(b-2)]^2+F(R),\\
F(R)&=\frac{-3R^2b^2+4Rb(b-2)+4(b^2-4)}4 .
\end{align}
The concave $F$ has endpoint values $41/100$ and $9/80$, so $N_1\ge(9/80)/(6b^2)>0$. Sylvester's criterion gives $0<S<I$. The unused polarization obeys $a\le a/g\le4/7$.

Each planar eigenvalue is greater than the determinant of its block, because the other is strictly less than one. Similarly each complementary eigenvalue exceeds the determinant of the complementary block. Since $hg\le4/3$,
\[
\frac{a^2-1/72}{4/3}>\frac17,\qquad
\frac{9/80}{6b^2(4/3)}>\frac1{320}.
\]
These exact comparisons prove \eqref{eq:margins} for all three modes. Hence $DQ>D/7$.

\subsection{Basis-free lift to the nine-field symbol}
Positivity of $Q$ alone is insufficient to handle the triple zero root. Set
\begin{equation}\label{eq:projection}
X=Q^{-1}B,\qquad E=I_6-CX.
\end{equation}
The identities $XC=I_3$, $BE=0$, $EC=0$, $E^2=E$ give
$Z=\operatorname{im}C\oplus\ker B$ with $\dim\ker B=3$.
Indeed every $z=Cq+r$ uniquely, where $q=Xz$ and $r=Ez\in\ker B$.
In the variables $(v,q,r)$ the evolution symbol acts by $(Qq,v,0)$.

Define the form explicitly by
\begin{equation}\label{eq:Hform}
\boxed{\quad
\mathcal H(v,z)=v^TDv+(Xz)^TDQ(Xz)+\|Ez\|_G^2 .\quad}
\end{equation}
Equivalently, in any fixed independent-coordinate basis with metric matrix $G$,
\begin{equation}\label{eq:H}
H=\diag(D,H_z),\qquad H_z=X^TDQX+E^TGE .
\end{equation}
It is positive definite: if the form vanishes, $v=Xz=Ez=0$, hence $z=0$. The symmetry identity is exact:
\[
H_zC=X^TDQ=B^T Q^{-T}DQ=B^TD,
\]
where $Q^TD=DQ$ was used in the last step. With \eqref{eq:block} this is $HL=L^TH$. The construction uses no eigenvector basis in either the plane or the kernel.

The matrices $M,D$ and $Q$ are invertible throughout the compact domain. Formulae \eqref{eq:Q}--\eqref{eq:H} are smooth in $R,n$ there, with local extensions through the endpoints. For explicit control one has $\|z\|_G\le\|C\|\|q\|+\|r\|_G$ and the $D$ and $DQ$ lower bounds control $\|v\|^2$ and $\|q\|^2$ uniformly. Equivalently the continuous positive form has strictly positive minimum eigenvalue and finite maximum eigenvalue on the compact domain, giving the claimed uniform constants. For a nonzero spatial covector use its unit direction; this defines a smooth degree-zero symmetrizer away from the zero covector. No smooth choice of individual eigenvectors is needed.

\subsection{Zero modes and degeneracies}
In the split coordinates the six-dimensional complementary block is invertible, and the zero block is exactly three-dimensional. It follows that $\ker L^2=\ker L$; the zero eigenvalue is semisimple. The characteristic polynomial is
\[
\det(cI_9-L)=c^3\det(c^2I_3-Q).
\]
If $Qv_j=\mu_jv_j$, the nonzero characteristic vectors are
$(v_j,Cv_j/c)$ for $c=\pm\sqrt{\mu_j}$; the zero vectors are $(0,r)$ with $r\in\ker B$. The form \eqref{eq:Hform} works even if eigenvalues coincide. In particular:
\begin{itemize}
\item At $R=0$, $Q=aI+knn^T$ has squared speeds $a$ twice and $61/63$ once.
\item At $s=1$, the transverse pair both have squared speed $a/g$; the longitudinal one is $(a+K_{LL})/h$.
\item At $s=0$, the three squared speeds are $a/h$, $(a+K_{TT})/g$, $a/g$. The rotation used to compute them never enters $H$.
\end{itemize}
Any other coincidence is covered by the same formula; no gap between positive roots occurs in a denominator. Since $H^{1/2}LH^{-1/2}$ is symmetric, its orthonormal eigenbasis transfers to a complete eigenbasis of $L$ with condition number at most $\sqrt{M_H/m}$ in fixed orthonormal coordinates. This proves Theorem~\ref{thm:main}.

\section{Independent exact certificate of the shifted margins}
The spectral proof above is analytic. A second verification certifies the shifted matrices directly, without using the completed square. For $m\in\{1/7,319/320\}$ define the polynomial
\begin{equation}\label{eq:fm}
f_m=(a+K_{LL}s-mh)(a+K_{TT}(1-s)-mg)
-K_{LT}K_{TL}s(1-s).
\end{equation}
It is $hg\det(S_{\rm plane}-mI)$, and in dimension two reversing the sign of this shifted matrix does not change its determinant. On each tile $i,j=0,\ldots,N-1$ substitute $R=(i+u)/(3N)$, $s=(j+v)/N$ and expand
$f_m=\sum_{k,l}A_{kl}u^kv^l$ of bidegree $(p,q)$.
In the tensor-product Bernstein basis the coefficient indexed by $(\alpha,\beta)$ is
\[
b_{\alpha\beta}=
\sum_{k=0}^{\alpha}\sum_{l=0}^{\beta}
A_{kl}\frac{\binom{\alpha}{k}\binom{\beta}{l}}
{\binom{p}{k}\binom{q}{l}} .
\]
The identity follows by expressing each monomial in the normalized Bernstein basis. Because the basis functions are nonnegative and their sum is one, each tile polynomial is bounded below by its least coefficient. Exact rational expansion yields Table~\ref{tab:bern}. The supplied independent checker computes every coefficient and checks the listed minima.
\begin{table}[ht]
\centering
\begin{tabular}{lcc}
\toprule
Shift $m$ & Tiles per coordinate $N$ & Global least coefficient of $f_m$\\
\midrule
$1/7$ & 1 & $86/441$\\
$319/320$ & 4 & $4183/2709504$\\
\bottomrule
\end{tabular}
\caption{Certified lower bounds over the entire closed rectangle $[0,1/3]\times[0,1]$. These are polynomial enclosure bounds, not values at sample points.}\label{tab:bern}
\end{table}
The leading diagonal numerator of the lower shifted matrix is at least $a-(1/7)(4/3)>0$; that of the upper shifted matrix is at least $2/63-(1/320)(4/3)>0$. The transverse polarization also satisfies the strict margins. By Sylvester's criterion this gives an independent proof of \eqref{eq:margins}. Finite exact evaluations of the full lift at axes, equilibrium and oblique configurations are useful regression checks, but the all-direction lift and uniformity follow analytically from \eqref{eq:H}.

\section{Interpretation and limitations}
The structural ingredient is the positive diagonal symmetrization of $BC$ at uniaxial states, followed by the lift controlling the full kernel. It is stronger than the real-root test for this family. In fact the positivity part alone continues to $0\le R\le1/2$ (there $K_{ij}>0$ and $N_0\ge a^2-1/32>0$); no upper speed bound on that larger interval is asserted. The strict subluminal margins established here apply on $[0,1/3]$; the shock range lies inside it.

At the tuned operating point the entire prescribed shock-state family therefore meets a uniform principal-part check for unrestricted spatial perturbation directions and all nine constrained fields, not only longitudinal perturbations. This is a frozen LRF conclusion in normalized variables. Uniformity in unnormalized variables would need control of $w$ and $w^{-1}$. A direction-dependent form does not supply a single Friedrichs symmetrizer for the spacetime matrices. We do not prove hyperbolicity relative to arbitrary time foliations, an open neighborhood of general triaxial states, constraint propagation for an alternative nonlinear formulation, nonlinear Cauchy well-posedness, Weyl covariance, shock formation, or spectral or nonlinear shock stability. Algebraic source terms can affect stability even though they do not enter the symbol. Nor does the analysis certify optimality of the operating point over transport parameters.

\paragraph{Reproducibility.}
The accompanying archive contains the unchanged symbolic checker and an independently constructed checker. The latter derives the constraint tangent by infinitesimal Lorentz boosts and reconstructs the four-dimensional stress and STF projection before extracting the pencil. Both are runnable without private input archives; the independent script's optional provenance-check mode is not needed for the mathematical checks. The original continuation regression is also included unchanged for provenance, not as proof of the broader predecessor claims. The proof here is analytic, with exact symbolic/rational supplementary certificates; no formal proof assistant or numerical eigenvalue decision is required.

\section*{AI usage declaration}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\bibliographystyle{unsrt}
\bibliography{T183_A_Rev1}
\end{document}